\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The q-analogue of the middle levels problem in dimension seven},pdfauthor={Vamshi Jandhyala}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\F}{\mathbf F}
\newcommand{\gb}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}_q}
\newcommand{\spn}[1]{\langle #1\rangle}

\title{The $q$-analogue of the middle levels problem in dimension seven}
\author{Vamshi Jandhyala}
\date{Preprint v1, December 2026}

\begin{document}
\maketitle
\vspace{-1.5em}

\begin{abstract}
Let $M_q(k)$ be the bipartite graph whose vertices are the $k$- and $(k+1)$-dimensional subspaces of $\F_q^{2k+1}$,
a $k$-space being adjacent to the $(k+1)$-spaces that contain it. Etzion conjectured in 2013 that $M_q(k)$ has a
Hamilton cycle for every $k$ and every prime power $q$, and proved it for $k\le2$. We prove it for $k=3$ and every
$q$, and for every $k\ge4$ when $q\ge16k^2$. Scalar multiplication by $\F_{q^{2k+1}}^*$ and duality reduce the
problem to a graph on the scalar orbits: a Hamilton cycle of it through a prescribed short path (or, when the number
of orbits is even, of it minus one vertex through a prescribed edge), traversed twice with one switch, lifts to a
single Hamilton cycle of $M_q(k)$. For large $q$ the orbit graph is a good spectral
expander, and P\'osa rotations performed independently at the two ends of a longest path supply the cycle. The
remaining cases $k=3$, $q\le19$ are settled by certificates checked by an independent program. The case $k=3$,
$q=2$, a graph on $23\,622$ vertices, is checked in the Lean proof assistant. Recent general theorems on Hamilton
cycles in expanders and in vertex-transitive graphs imply the conjecture for all but finitely many pairs $(q,k)$, with
thresholds that are not explicit; our results are explicit, and the first covers every $q$.
\end{abstract}

\section{The question}

The middle levels conjecture, that the subsets of size $k$ and $k+1$ of a $(2k+1)$-set can be listed in a cycle in
which consecutive sets differ by one element, was proved by M\"utze~\cite{Mut16} (see also~\cite{GMN18}). Etzion
asked for the $q$-analogue~\cite{Etz14}. Let $q$ be a prime power, $k\ge1$ and $d=2k+1$, and let $M_q(k)$ be the
graph on the $k$- and $(k+1)$-dimensional subspaces of $\F_q^d$ in which a $k$-space and a $(k+1)$-space are
adjacent when the first lies in the second.

\textbf{Conjecture} (Etzion~\cite[Conjecture~1]{Etz14}; also~\cite[Research problem~96]{EtzSurvey}). \emph{For every
$k\ge1$ and every prime power $q$, $M_q(k)$ has a Hamilton cycle.}

Etzion proved the case $k=1$ (after Corollary~2 of~\cite{Etz14}) and the case $k=2$~\cite[Theorem~4]{Etz14}. His method takes the orbits of the multiplicative
group of $\F_{q^d}$ (the classes of cyclic shifts, which play the part of necklaces) and lifts a path meeting each
orbit once to a cycle by repeated multiplication~\cite[Theorem~1]{Etz14}. He noted that for $k\ge3$ a vertex is
adjacent to only a small fraction of the orbits, so the path is harder to find~\cite[Section~5]{Etz14}.

Two recent general theorems settle the conjecture asymptotically. The graph $M_q(k)$ is bipartite, regular of degree
$[k+1]=(q^{k+1}-1)/(q-1)$, and its second largest singular value is $\sqrt q\,[k]$ by Srinivasan's explicit singular values of the
inclusion maps~\cite[Theorem~1.2]{Sri14}, at most $q^{-1/2}\le2^{-1/2}$ times the degree, since $[k+1]>q[k]$. (Our
Lemma~\ref{lem:spec} below concerns the orbit graph, not $M_q(k)$ itself.) So the theorem of Brada\v{c}
and Janzer on bipartite spectral expanders~\cite[Corollary~1.4]{BJ26} applies once the degree exceeds
$(C\log|V|)^{10^8}$ and $|V|$ is large enough. The graph is also connected and vertex-transitive: the general linear
group is transitive on each level, and taking the annihilator under a nondegenerate bilinear form exchanges the two
levels and preserves adjacency. So the theorem of Ma and Zhao~\cite[Theorem~1.1]{MZ26}, proved independently in Lean by
Buci\'c~\cite{Buc26}, that a connected vertex-transitive graph of degree at least an absolute constant $d_0$ is
Hamiltonian, applies whenever $[k+1]\ge d_0$. As the degree $[k+1]\ge q^k$ grows faster than any fixed power of $\log|V|\le(k+1)^2\log q+1$ in each direction,
each theorem covers all but finitely many pairs $(q,k)$. Neither threshold is given explicitly, so neither decides any
particular case. We prove:

\begin{theorem}\label{thm:k3}
For every prime power $q$, the graph $M_q(3)$ on the $3$- and $4$-dimensional subspaces of $\F_q^7$ has a Hamilton
cycle.
\end{theorem}

\begin{theorem}\label{thm:large}
For every $k\ge4$ and every prime power $q\ge16k^2$, $M_q(k)$ has a Hamilton cycle.
\end{theorem}

Theorem~\ref{thm:k3} is a complete case of the conjecture; the small values of $q$ lie far below the thresholds of the
general theorems. Theorem~\ref{thm:large} is an explicit form, for each fixed $k$, of the asymptotic statement above.

The proofs share one reduction (Sections~\ref{sec:orbit}--\ref{sec:paths}). Let $G$ be the graph on the scalar
orbits. When the number of orbits is odd, a Hamilton cycle of $G$ through a prescribed path of five vertices, traversed
twice with one switch inside that path, lifts to a Hamilton cycle of $M_q(k)$; when it is even, the same holds for a
Hamilton cycle of $G$ minus one prescribed vertex through a prescribed edge. For $q=2$ we lift a labelled closed walk obtained by doubling a greedy path in $G$. Here and below $n$ is the
number of orbits on each level. For large
$q$ such cycles are found by rotations in an expander (Sections~\ref{sec:expansion}--\ref{sec:k3}). For $k=3$ and
$q\le19$ they are found by computer and checked independently (Section~\ref{sec:finite}).

\section{The orbit graph}\label{sec:orbit}

Throughout, $K=\F_q$, $L=\F_{q^d}$ with $d=2k+1$, and we identify $\F_q^d$ with $L$. Write $[i]=(q^i-1)/(q-1)$,
$C=L^*/K^*$ (a cyclic group of order $N=[d]$, written additively when convenient) and $\spn{\cdots}$ for $K$-span. For
subspaces $U,V$ write $UV$ for the $K$-span of all products $uv$.

\begin{lemma}\label{lem:free}
For $z\in L\setminus K$ and a $K$-subspace $U$ of dimension $k$ or $k+1$, $zU\ne U$. So $C$ acts freely on each of
the two levels of $M_q(k)$, and the number of orbits on each level is
\[
 n=\gb{d}{k}\Big/[d].
\]
\end{lemma}

\begin{proof}
If $zU=U$ then $U$ is a vector space over the field $K[z]$, whose degree over $K$ divides both $d$ and $\dim U$.
Since $\gcd(d,k)=\gcd(d,k+1)=1$, $K[z]=K$. The count follows because both levels have $\gb dk=\gb d{k+1}$ elements.
\end{proof}

Fix a nonzero $K$-linear functional $\ell:L\to K$ and the nondegenerate symmetric pairing $(u,v)\mapsto\ell(uv)$;
write $U^\perp$ for the annihilator. Every nonzero functional is $v\mapsto\ell(cv)$ for some $c\in L^*$, so changing
$\ell$ multiplies every annihilator by one fixed scalar; nothing below depends on the choice. Choose a
representative $k$-space $S_i$ in each orbit, $i=1,\dots,n$. The $(k+1)$-spaces are exactly the $(cS_i)^\perp$, since
$\perp$ is an inclusion-reversing bijection between the levels and $(cU)^\perp=c^{-1}U^\perp$.

For indices $i,j$ let $\Lambda(i,j)=\{c\in C: cS_j\subseteq S_i^\perp\}$, the \emph{labels} of $(i,j)$. The
condition says $\ell(c\,s s')=0$ for all $s\in S_i$, $s'\in S_j$, so $\Lambda(i,j)=\Lambda(j,i)$, and
$\Lambda(i,j)\ne\varnothing$ exactly when $S_iS_j\ne L$. By bilinearity, for $u,v\in C$,
\begin{equation}\label{eq:adj}
 uS_i\subseteq(vS_j)^\perp\iff uv\in\Lambda(i,j).
\end{equation}
Let $A$ be the $n\times n$ matrix with $A_{ij}=|\Lambda(i,j)|$. Row $i$ counts the $k$-spaces inside the
$(k+1)$-space $S_i^\perp$, each written once as $cS_j$, so every row sum is $D=[k+1]$. The \emph{orbit graph} $G$
has vertex set $\{1,\dots,n\}$, with $i\ne j$ adjacent when $A_{ij}>0$.

\section{Lifting a labelled closed walk}\label{sec:lift}

A \emph{labelled closed walk} of length $2n$ is a cyclic sequence of indices $i_0,i_1,\dots,i_{2n-1}$ ($i_{2n}=i_0$)
with labels $a_t\in\Lambda(i_t,i_{t+1})$, in which every index occurs exactly once at an even position and exactly
once at an odd position. Consecutive indices may coincide (then $a_t\in\Lambda(i,i)$). Its \emph{translation} is
$\tau=\sum_{t=0}^{2n-1}(-1)^{t+1}a_t\in C$.

\begin{lemma}\label{lem:lift}
If a labelled closed walk has translation generating $C$, then $M_q(k)$ has a Hamilton cycle.
\end{lemma}

\begin{proof}
Put $x_0=0$ and $x_{t+1}=a_t-x_t$ in $C$, and let the $t$-th vertex be $x_tS_{i_t}$ for even $t$ and
$(x_tS_{i_t})^\perp$ for odd $t$ (multiplicative notation for the scalar action). By~\eqref{eq:adj} consecutive
vertices are adjacent, since $x_t+x_{t+1}=a_t$. Unwinding, $x_{2n}=\tau$. Starting instead from $x_0=c$ changes $x_t$
to $x_t+(-1)^tc$, so the walks started at $0,\tau,2\tau,\dots,(N-1)\tau$ join end to end into a closed walk of length
$2nN$ returning to its start, since $N\tau=0$. In it position $t$ of copy $j$ carries $x_t+(-1)^tj\tau$; as $\tau$
generates $C$ these run through all of $C$. With Lemma~\ref{lem:free}, every vertex of $M_q(k)$ occurs exactly once:
$2nN$ is the number of vertices.
\end{proof}

We use two ways to build such walks from Hamilton cycles of $G$ through a prescribed path.

\begin{lemma}[odd case]\label{lem:odd}
Let $n$ be odd. Suppose there are indices $s,t,w_1,w_2,w_3$ and $\lambda,\mu_1,\mu_2,\mu_3\in C$ with
$\lambda\in\Lambda(w_m,s)$ and $\mu_m\in\Lambda(w_m,t)$ for $m=1,2,3$, such that
$2\mu_2-\mu_1-\mu_3$ generates $C$. If $G$ has a Hamilton cycle containing the path $(w_1,s,w_2,t,w_3)$, then
$M_q(k)$ has a Hamilton cycle.
\end{lemma}

\begin{proof}
Orient the cycle as $w_1,s,w_2,t,w_3,\dots$ and traverse it twice with the same labels on both passes, using
$\lambda,\lambda,\mu_2,\mu_3$ on the first four edges. Since $n$ is odd, each index occurs once at an even and once at
an odd position, and the two passes contribute opposite signs, so the translation is $0$. Now replace the first
pass's segment by $(w_1,t,w_2,s,w_3)$ with labels $\mu_1,\mu_2,\lambda,\lambda$. This keeps the parity of every
position. The translation changes by
$(-\mu_1+\mu_2-\lambda+\lambda)-(-\lambda+\lambda-\mu_2+\mu_3)=2\mu_2-\mu_1-\mu_3$, a generator. Apply
Lemma~\ref{lem:lift}.
\end{proof}

\begin{lemma}[even case]\label{lem:even}
Suppose there are indices $s,v,v'$ and $\lambda_1\in\Lambda(v,s)$, $\lambda_2\in\Lambda(s,s)$,
$\lambda_3\in\Lambda(s,v')$, $\nu\in\Lambda(v,v')$, such that $\nu-\lambda_1+\lambda_2-\lambda_3$ generates $C$. If $n$
is even and $G-s$ has a Hamilton cycle through the edge $vv'$, then $M_q(k)$ has a Hamilton cycle.
\end{lemma}

\begin{proof}
The cycle has odd length $n-1$. Traverse it twice with the same labels, starting with the edge $vv'$; on the first
pass only, replace that edge by $v,s,s,v'$ with labels $\lambda_1,\lambda_2,\lambda_3$. The first pass now has even
length $n+1$, so later positions keep their parity, the second pass still has the opposite signs, and $s$ occurs at
one even and one odd position. All edges cancel except the second-pass copy of $vv'$ and the three new ones, giving
translation $\pm(\nu-\lambda_1+\lambda_2-\lambda_3)$. Apply Lemma~\ref{lem:lift}.
\end{proof}

\section{The prescribed paths}\label{sec:paths}

Throughout this section $k\ge3$. We choose the orbit representatives so that the spaces named below ($S$, $T$ and the
$W_u$, or $S$, $V_c$ and $V_b$) are themselves representatives of their orbits; this is possible because they lie in
distinct orbits (Lemmas~\ref{lem:distinct} and~\ref{lem:evenpath}), and the labels below refer to these
representatives.

Let $x\in L$ and $P_i=\spn{1,x,\dots,x^i}$. When $x$ has degree $d$ over $K$, a polynomial in $x$ of degree $<d$ is
zero only if all its coefficients are, and $P_iP_j=P_{i+j}$ for $i+j<d$.

\subsection{Odd orbit counts}

Assume $x$ has degree $d$ and put
\[
 S=P_{k-1},\qquad T=P_{k-2}+\spn{x^{k+1}},\qquad W_u=(S+uT)^\perp\quad(u=1,\ 1+x,\ x).
\]
Since $uP_{k-2}\subseteq P_{k-1}$ for these $u$, $S+uT=S+\spn{ux^{k+1}}$ has dimension $k+1$, and it contains $S$ and
$uT$. So in $G$ (using the indices of these spaces) $1\in\Lambda(W_u,S)$ and $u\in\Lambda(W_u,T)$.

\begin{lemma}\label{lem:distinct}
Let $k\ge3$. The orbits of $S,T,W_1,W_{1+x},W_x$ are five distinct indices.
\end{lemma}

\begin{proof}
$ST\supseteq P_{2k-3}+x^{k+1}P_{k-1}=L$, since $k+1\le2k-2$; but $S^2=P_{2k-2}\ne L$. If $T=cS$ then $ST=cS^2\ne L$,
so $S,T$ are in different orbits. If $W_u=cT$ then $S\subseteq(cT)^\perp$, so $\ell(cST)=0$, impossible as $ST=L$. If
$W_u=cS$ then $c$ annihilates $S(S+uT)\supseteq P_{2k-2}+ux^{k+1}P_{k-1}$; in each case the last term supplies
$x^{2k-1}$ and $x^{2k}$ modulo $P_{2k-2}$ (for $u=1+x$ use $x^{k+1+i}(1+x)$ with $i=k-3,k-2$), so the span is $L$,
impossible. Finally the three spaces $S+uT$ are distinct, being different modulo $S$. If two of them were in the same
orbit, one would contain $S$ and $zS$ for some $z\notin K$, with $S\ne zS$ by Lemma~\ref{lem:free}, so
$\dim(S\cap zS)=k-1$. Take $0\ne f=zg$ in $S\cap zS$ with $f,g\in S$, divide by the common factor of $f$ and $g$ as
polynomials in $x$, and write $z=f/g$ with $f,g$ coprime of degree $\le k-1$. If $zh=l$ with $h,l$ of degree $\le
k-1$ then $fh=gl$ holds as polynomials (degrees $\le2k-2<d$), so $h=gb$, $l=fb$, and $\dim(S\cap
zS)=k-\max(\deg f,\deg g)$. Hence $f,g$ are independent of degree $\le1$, and $S+zS=g^{-1}(gP_{k-1}+fP_{k-1})=g^{-1}P_k$.
Its annihilator is in the orbit of $S$: a nonzero $c$ with $\ell(cP_{2k-1})=0$ has $cP_{k-1}\subseteq P_k^\perp$,
with equal dimensions. So some $W_u$ would be in the orbit of $S$, which was excluded.
\end{proof}

\begin{lemma}\label{lem:x}
If $N$ is odd, there is $x\in L$ whose class $x/(1+x)^2$ generates $C$. Such an $x$ has degree $d$.
\end{lemma}

\begin{proof}
Characters of $C$ are the characters of $L^*$ trivial on $K^*$. For a prime $p\mid N$, the indicator that $y\in C$ is
not a $p$-th power is $1-\frac1p\sum_{\chi^p=1}\chi(y)=(1-\frac1p)\bigl(1-\frac1{p-1}\sum_{\mathrm{ord}\chi=p}\chi(y)\bigr)$.
Multiplying over the $w$ primes dividing $N$, the indicator that $y$ generates $C$ is a positive constant times $1+E(y)$,
where $E$ is a combination of nontrivial characters whose coefficients have absolute values summing to $2^w-1$
(characters of distinct prime orders multiply to nontrivial characters unless all are trivial). Let $Q=q^d$. For
nontrivial $\chi$ the sum $J=\sum_{x\ne0,-1}\chi(x)\chi^{-2}(1+x)$ has $|J|=\sqrt Q$: putting $x=-c_1$, $1+x=c_2$
shows $J=\chi(-1)\sum_{c_1+c_2=1}\chi(c_1)\chi^{-2}(c_2)$, a Jacobi sum of two nontrivial characters ($N$ is odd, so
$\chi^2\ne1$) whose product $\chi^{-1}$ is nontrivial, and such sums have absolute value $\sqrt Q$~\cite[Theorem~5.22]{LN97}.
Hence the number of $x\ne0,-1$ with
$x/(1+x)^2$ generating $C$ is a positive constant times at least $Q-2-(2^w-1)\sqrt Q$. Every prime factor of $N$ is
odd. If $q=2$ then $3\nmid N=2^d-1$, as $d$ is odd, so every prime factor is at least $5$ and $4^w\le N<Q$. If $q\ge3$
then at most one prime factor is below $4$, and $4^w\le\frac43N<Q$ as $N\le(Q-1)/2$. Thus $2^w<\sqrt Q$ and the count
is positive. If $x$ lay in a
proper subfield $F$, the class of $x/(1+x)^2$ would lie in the image of $F^*$, a proper subgroup of $C$.
\end{proof}

For $Q>211$ the existence of such $x$ also follows from the theorem of Booker, Cohen, Sutherland and
Trudgian~\cite[Theorem~1]{BCST18}: it gives $y$ with $y$ and $y(1-y)$ both primitive in $L$, and $x=y/(1-y)$ has
$x/(1+x)^2=y(1-y)$. The elementary argument above covers every $Q$.

\begin{corollary}\label{cor:odd}
If $n$ is odd and $G$ has a Hamilton cycle through $(W_1,S,W_{1+x},T,W_x)$ for the $x$ of Lemma~\ref{lem:x}, then
$M_q(k)$ has a Hamilton cycle.
\end{corollary}

\begin{proof}
$N=[d]$ is a sum of $d$ powers of $q$, hence odd (for $q$ odd, an odd number of odd terms). In Lemma~\ref{lem:odd}
take $\lambda=0$ (the label $1$) and $\mu_1,\mu_2,\mu_3$ the classes of $1,1+x,x$; then $2\mu_2-\mu_1-\mu_3$ is the
class of $(1+x)^2/x$, a generator.
\end{proof}

\subsection{Even orbit counts}

If $q$ is even, all factors $q^i-1$ are odd, so $\gb dk$ and $[d]$ are odd and so is $n$. Hence $n$ even forces $q$
odd. Then let $x$ be a primitive element of $L$, take $\ell$ to be the coefficient of $x^{2k}$ in the basis
$1,x,\dots,x^{2k}$, put $e=\ell(x^{2k+1})$, and choose distinct $c,b\in K$ with $c+b=-e$ (possible as $q$ is odd:
avoid $c=-e/2$). Let
\[
 S=P_{k-1},\qquad V_t=P_{k-2}+\spn{x^k+tx^{k-1}}\quad(t=c,b).
\]

\begin{lemma}\label{lem:evenpath}
$S,V_c,V_b$ lie in three distinct orbits; $1\in\Lambda(V_c,S)\cap\Lambda(S,S)\cap\Lambda(S,V_b)$ and
$x\in\Lambda(V_c,V_b)$. So if $n$ is even and $G-S$ has a Hamilton cycle through the edge $V_cV_b$, then $M_q(k)$
has a Hamilton cycle.
\end{lemma}

\begin{proof}
If $zV_c=V_b$ then $z=z\cdot1\in V_b\subseteq P_k$, and $z(x^k+cx^{k-1})$ has degree $\deg z+k\le2k$, with no
reduction, and lies in $P_k$; so $z\in K$ and $V_c=V_b$, which fails as $c\ne b$. If $zS=V_t$ then $z\in V_t\subseteq
P_k$, so $zx^{k-1}$ has degree $<d$ and lies in $P_k$, giving $\deg z\le1$; and $1=zs$ with $s\in S$ forces $\deg z=0$.
The labels: $V_cS$, $SS$, $SV_b$ lie in $P_{2k-1}$, which $\ell$ kills; and $\ell(x\cdot V_cV_b)=0$ because $x$ times
any product involving $P_{k-2}$ has degree $\le2k-1$, while
$\ell\bigl(x(x^k+cx^{k-1})(x^k+bx^{k-1})\bigr)=\ell(x^{2k+1})+(c+b)=0$. In Lemma~\ref{lem:even} the translation is
the class of $x$, a generator.
\end{proof}

\section{Expansion}\label{sec:expansion}

For $1\le j<d$ let $U_j$ map functions on $j$-spaces to functions on $(j+1)$-spaces, $(U_jf)(Y)=\sum_{X\subset Y}f(X)$.
Counting the $(j+1)$-spaces containing $X+X'$ and the $(j-1)$-spaces inside $X\cap X'$ gives, for the adjoint
$U_j^*$,
\begin{equation}\label{eq:incidence}
 U_j^*U_j=U_{j-1}U_{j-1}^*+([d-j]-[j])\,I
\end{equation}
(both off-diagonal sides are $1$ exactly when $\dim(X\cap X')=j-1$; on the diagonal they are $[d-j]$ and $[j]$).

\begin{lemma}\label{lem:spec}
On vectors orthogonal to the constants, $\|A\|\le q[k-1]$, so $\|A/D\|<1/q$.
\end{lemma}

The singular values of the maps $U_j$ are known exactly~\cite{Sri14}; the following short argument gives the bound we
need for the orbit graph.

\begin{proof}
The operators commute with the scalar action and map constants to constants, so they preserve the spaces $Z_j$ of
$C$-invariant functions of sum zero on $j$-spaces. $Z_1=0$, as $C$ is transitive on lines. By~\eqref{eq:incidence},
$\|U_j|_{Z_j}\|^2\le\|U_{j-1}|_{Z_{j-1}}\|^2+[d-j]-[j]$, so $\|U_k|_{Z_k}\|^2\le\sum_{j=2}^k([d-j]-[j])$. Since
$[d-j]-[j]=\sum_{i=j}^{2k-j}q^i$, the sum is $\sum_i\#\{2\le j\le\min(i,2k-i)\}q^i=q^2[k-1]^2$, the coefficient of
$q^i$ in $q^2[k-1]^2$ being the number of pairs in $\{1,\dots,k-1\}^2$ with sum $i$. Invariant functions on
$k$-spaces are functions on orbits, all of size $N$, and identifying $(k+1)$-space orbits with $k$-space orbits by
$\perp$ turns $U_k$ into $A$. Finally $q[k-1]/[k+1]<1/q$ as $[k+1]>q^2[k-1]$.
\end{proof}

Measure sets of indices as fractions of $n$, and for $0<s\le1$ put $b_q(s)=(1-s)/(1+(q^2-1)s)$.

\begin{lemma}[mixing]\label{lem:mix}
Let $X$ be a set of indices of fraction $s$. From the rows of $A$ indexed by $X$ remove entries of total weight at most
$\delta Dsn$, $0\le\delta\le1$. The columns with a nonzero remaining entry miss at most a fraction $b_q(s)+2\delta$ of
all indices. In particular two disjoint sets both of fraction greater than $1/(q+1)$ are joined by an edge of $G$.
\end{lemma}

This is a form of Tanner's spectral bound on neighbourhoods~\cite{Tan84}.

\begin{proof}
Write $\mathbf 1_X=s\mathbf 1+g$ with $g\perp\mathbf1$, $\|g\|^2=s(1-s)n$. By Lemma~\ref{lem:spec},
$\|A\mathbf1_X/D\|^2\le n\bigl(s^2+q^{-2}s(1-s)\bigr)$. The remaining vector $h$ satisfies $0\le h\le A\mathbf1_X/D$ and
$\sum h\ge(1-\delta)sn$, as the column sums of $A$ are $D$. If $h=0$ then $\delta=1$ and the claim is empty, as
$b_q(s)+2\ge1$. Otherwise, by Cauchy--Schwarz its support has size at least
$(\sum h)^2/\|h\|^2\ge(1-\delta)^2n\,q^2s/(1+(q^2-1)s)=(1-\delta)^2(1-b_q(s))n\ge(1-b_q(s)-2\delta)n$. For the last
claim take $\delta=0$: $b_q$ is decreasing with $b_q(1/(q+1))=1/(q+1)$, so the neighbourhood of one set meets the
other, and as the sets are disjoint the meeting entry is off the diagonal.
\end{proof}

\section{Rotations}\label{sec:rot}

Let $J$ be a prescribed path of at most five vertices in a graph $H$ (here $G$ or $G-s$), and $P=(v_1,\dots,v_m)$ a
longest path of $H$ containing $J$ (in either direction). A \emph{rotation} at the end $v_1$ with pivot $v_i$
($2\le i<m$, $v_i\notin J$, $v_1v_i$ an edge) replaces $P$ by $(v_{i-1},\dots,v_1,v_i,\dots,v_m)$; this is P\'osa's
rotation~\cite{Pos76}. Rotations at both ends of a longest path in a pseudo-random graph, and the
use of segments of the path that rotations leave intact, appear in Krivelevich and Sudakov~\cite{KS03} and in Hefetz,
Krivelevich and Szab\'o~\cite{HKS09}; we adapt them to a prescribed path and to explicit constants. The rotation
at $v_1$ deletes the edge $v_{i-1}v_i$, which is not an edge of $J$, adds $v_1v_i$, keeps the vertex
set and the far end, and gives a longest path containing $J$; so every end of such a path has all its $H$-neighbours on
the path. Rotations at $v_m$ are defined by reversal. Relative to a fixed reference path, a vertex is
\emph{available} if both its reference-path edges are still present; we pivot only at available vertices, and then
the new end is one of the pivot's two reference neighbours. Only pivots and the ends they produce lose reference
edges. A rotation deletes one edge, so it breaks at most one of a family of disjoint reference intervals.

\begin{proposition}\label{prop:large}
Let $k\ge4$ and $q\ge16k^2$, let $H$ be $G$ or $G$ minus one vertex, and let $J$ be a path of $2$ to $5$ vertices of
$H$. Then $H$ has a Hamilton cycle containing $J$.
\end{proposition}

\begin{proof}
Here $\frac12q^{a}<n<2q^{a}$ with $a=k(k-1)$, since $\gb dk/q^{k(k+1)}=\prod_{i=1}^k(1-q^{-(k+1+i)})/(1-q^{-i})\in
(1,2)$ and $q^{2k}<[d]<2q^{2k}$. Let $P$ be a longest path of $H$ containing $J$, fix one end, and let $R_t$ be the
set of ends obtainable from the other in at most $t$ rotations, $s_t=|R_t|/n$. Then
\begin{equation}\label{eq:grow}
 3s_{t+1}\ge1-b_q(s_t)-8/n.
\end{equation}
Indeed, let $w$ be in the matrix neighbourhood of $R_t$ (Lemma~\ref{lem:mix} with $\delta=0$), not in $R_t$, not an
end of $P$, not in $J$ and not the deleted vertex: at most $8$ vertices are excluded. Take an end $v\in R_t$ adjacent
to $w$ and a path realising it. Then $w$ lies on that path. If $w$ is available, rotating at it puts a reference
neighbour of $w$ in $R_{t+1}$. Otherwise $w$ lost a reference edge, as an earlier pivot (and then a reference
neighbour of $w$ is in $R_t$) or as a produced end (excluded, as $w\notin R_t$). So the neighbourhood has size at most
$|R_t|+2|R_{t+1}|+8$.

While $s_t\le q^{-2}$ we have $1-b_q(s_t)\ge q^2s_t/2$ and $8/n\le8s_t$, so~\eqref{eq:grow} gives $s_{t+1}\ge qs_t$
(as $q\ge256$). Since $s_0\ge1/n$ and $q^a/n>1/2$, we get $s_a\ge q^{-2}$; then $b_q(q^{-2})<\frac12$ gives
$s_{a+1}>0.15$, and $b_q(0.15)<0.01$ gives $s_{a+2}>0.30$. Put $r=a+2$. No end has a neighbour off $P$ except
possibly the deleted vertex, so $|P|/n\ge1-b_q(0.3)-1/n>1-4/q^2-1/n$.

Let $m=2r+2$, $\beta=1/(m+1)$; as $m+1=2k^2-2k+7\le2k^2$ we have $q\beta\ge8$. Choose $m$ disjoint intervals of $P$ of
$\lceil\beta n\rceil+7$ vertices each; they fit, as $m(\beta+8/n)=1-\beta+8m/n<1-4/q^2-1/n$ (using $\beta\ge8/q$ and
$n>q^{12}/2$). For an interval $B$, call a vertex $v$ \emph{bad} if some longest path containing $J$ and $B$
(consecutively, in either order) has $v$ as an end from which fewer than $\beta n/7$ ends are reachable by rotations
with available pivots internal to $B$ and outside $J$. We claim fewer than $\beta n/7$ vertices are bad. Otherwise pick
a witness path for each of $\lceil\beta n/7\rceil$ bad vertices and add their full reachable sets one witness at a time
until the union first has fraction $s\ge\beta/7$; then $s<2\beta/7$. The argument for~\eqref{eq:grow}, applied inside
$B$ (whose vertices and order are the same in every witness at the start), shows that every internal position of $B$
outside $J$ in the matrix neighbourhood of the union is in the union or next to it in the order of $B$: at most $3sn$
positions, out of at least $\beta n$. Hence by Lemma~\ref{lem:mix}
\[
 \tfrac{\beta}{7}<\beta-3s\le b_q(s)\le\frac1{q^2s}\le\frac7{q^2\beta}\le\frac{7\beta}{64}<\frac\beta7,
\]
a contradiction. (We used $b_q(s)\le1/(q^2s)$, which is $q^2s(1-s)\le1+(q^2-1)s$.)

At most $m\beta n/7<0.3n$ vertices are bad for some interval, so within $r$ rotations the moving end reaches a vertex
good for every interval; at most $r$ intervals are broken. From the new path as reference, move the other end in the
same way to a vertex good for every interval; at most $r$ further intervals break, so two, $B_1$ before $B_2$, are
intact. Rotate the first end using pivots in $B_1$ only and the second using pivots in $B_2$ only. A rotation at the
first end reverses a prefix ending before its pivot, one at the second end a suffix starting after it, so the two
families do not interact: every pair from the two reachable sets occurs as the ends of one path. The sets lie in $B_1$
and $B_2$ together with the two ends, so they are disjoint, and each has fraction at least $\beta/7\ge8/(7q)>1/(q+1)$.
By Lemma~\ref{lem:mix} an edge joins them, closing a cycle $Z$ on the vertex set of $P$ through $J$.

Finally $H-J$ is connected: a component of fraction $1/n\le s\le1/2$ would have its matrix neighbourhood inside
itself and at most $6$ removed vertices, but $1-b_q(s)-s=(q^2-1)s(1-s)/(1+(q^2-1)s)\ge(q^2-1)/(2(n+q^2-1))>6/n$. If
$Z$ missed a vertex, an edge of $H-J$ would join a vertex $z\in Z\setminus J$ to a missed vertex; removing a cycle edge
at $z$ (not an edge of $J$) and adding that edge gives a longer path containing $J$, a contradiction.
\end{proof}

\section{Dimension seven, \texorpdfstring{$q\ge23$}{q >= 23}}\label{sec:k3}

For $k=3$, $n=(q^2-q+1)(q^4+q^3+q^2+q+1)=q^6+q^4+q^3+q^2+1$ (odd), $D=(q+1)(q^2+1)$, and on vectors orthogonal to the constants $\|A/D\|\le q/(q^2+1)$. Proposition~\ref{prop:large}
assumes $k\ge4$. For $k=3$ we use the following finer information, which reaches $q=23$.

\begin{lemma}[multiplicity]\label{lem:mult}
Let $k=3$. Off the diagonal every entry of $A$ is $0$ or $1$. Every diagonal entry is $1$ or $q+1$, and at most
$H=q^4+q^2+1$ diagonal entries equal $q+1$.
\end{lemma}

\begin{proof}
Suppose a $4$-space $Y$ contains $R$ and $zR$ for a $3$-space $R$ and $z\notin K$. Then $\dim(R\cap zR)=2$; with
$B=R\cap z^{-1}R$, the planes $B$ and $zB=zR\cap R$ of $R$ meet, so there is $v\ne0$ with $v,zv\in B$, whence
$v,zv,z^2v\in R$ and $R=v\spn{1,z,z^2}$, $Y=R+zR=v\spn{1,z,z^2,z^3}$. A nonzero $c$ annihilating $v\spn{1,\dots,z^5}$ gives
$c\spn{1,z,z^2}\subseteq Y^\perp$, so $Y^\perp$ is in the orbit of $R$: a repeated entry is diagonal. Diagonal entries
are positive since $\dim R^2\le6$. For $R=v\spn{1,z,z^2}$, $R^2=v^2\spn{1,\dots,z^4}$ has dimension $5$, so the
diagonal entry is $(q^2-1)/(q-1)=q+1$. The group $\mathrm{PGL}_2(K)$, of order $q^3-q$, acts freely on $L\setminus K$
by M\"obius maps (a fixed point would have degree $\le2$) and preserves the orbit of $\spn{1,z,z^2}$ (multiply by the
squared denominator). So these orbits number at most $(q^7-q)/(q^3-q)=H$.
\end{proof}

For orbits of three-dimensional subspaces under scalar multiplication see also~\cite{CPZ24}.

\begin{proposition}\label{prop:k3}
Let $k=3$, $q\ge23$, and $J=(W_1,S,W_{1+x},T,W_x)$. Then $G$ has a Hamilton cycle containing $J$.
\end{proposition}

\begin{proof}
All decimals are exact rationals, evaluated in \texttt{verify/bounds/bounds\_recheck.py}. We have $q^6\le n<1.01q^6$ and
$D-q-8\ge q^3$. Fix a longest path $P$ containing $J$, one end fixed and one moving, and let $S_j$ be the set of ends
reachable in at most $j$ rotations, of fraction $s_j$.

\emph{Three rotations.} Distinct pivots give distinct first ends, and by Lemma~\ref{lem:mult} the moving end has at
least $D-(q+1)$ distinct neighbours; so $s_1\ge(D-q-8)/n\ge0.99/q^3$. For the second rotation discard from the
neighbourhood of $S_1$ the two ends, $J$, the first pivots and the first ends (at most $2(D+1)+7$ vertices); the rest are
available, and each new end is a reference neighbour of at most two of them, so by Lemma~\ref{lem:mix}
$2s_2\ge1-b_q(s_1)-(2D+9)/n>0.90/q$, using $1-b_q(s_1)\ge0.99/(q+0.99)>0.94/q$ and $(2D+9)/n<5/q^3<0.04/q$. For a
third rotation we may in addition bar any set of pivots of fraction $f$. For each end in $S_2$ fix a realising path;
at most four of its vertices lost reference edges; discarding them and the diagonal costs weight at most $q+5$ per row.
Lemma~\ref{lem:mix} with $\delta=(q+5)/D$ gives
\[
 s_3\ge\tfrac12\bigl(1-b_q(0.45/q)-2(q+5)/D-7/n-f\bigr),
\]
and $b_q(0.45/q)<0.09$, $2(q+5)/D<0.005$, $7/n<0.001$, so $s_3>0.44$ for $f=0$ and $s_3>0.12$ for $f\le0.569$. Since
no end has a neighbour off $P$, $|P|/n\ge1-b_q(0.44)>0.997$.

\emph{Intervals.} Let $B$ be an interval of $P$ of $\lceil0.142n\rceil+7$ vertices, and define bad vertices for $B$ as
in Proposition~\ref{prop:large} with threshold $0.042n$. We claim fewer than $0.03n$ are bad. Otherwise take
$m_0=\lceil0.03n\rceil$ bad vertices with witness paths. For a collection of witnesses let $R_t$ be the union of their
ends reachable in at most $t$ rotations inside $B$, of fraction $s$. If $s\ge0.021$ then
\begin{equation}\label{eq:step}
 |R_{t+1}|/n\ge F_{q,t}(s):=0.071-\tfrac12b_q(s)-(t+4)/D.
\end{equation}
For this, mark the positions of $B$ next to $R_{t+1}$ in the order of $B$ (at most $2|R_{t+1}|$). For an end in $R_t$
with a realising sequence, every earlier pivot is marked (it produced an end next to it); an unmarked internal
position of $B$ outside $J$ adjacent to the current end, if available, would produce an end next to it and be marked;
otherwise it is one of the at most $t$ ends produced so far. So from each row it suffices to discard those ends and
the diagonal. By Lemma~\ref{lem:mult} the average weight discarded per row is at most $t+1+qH/(sn)\le t+4$, since
$q(q^4+q^2+1)/(0.021q^6)<3$. Lemma~\ref{lem:mix} applied to the remaining support, which must avoid every unmarked
eligible position, gives $0.142-2|R_{t+1}|/n\le b_q(s)+2(t+4)/D$, which is~\eqref{eq:step}.

If $m$ witnesses cover a set of fraction $s$ at time $t$, then some $\lceil\theta m\rceil$ of them cover fraction at
least $\theta s$ (choose a covering witness for each vertex, then a random subset of that size). For $q=23$ (where
$n=148\,328\,427$) retain $\lceil0.75m\rceil$ witnesses before each of rounds $t=0,\dots,29$ and $\lceil0.8m\rceil$
before rounds $30,\dots,55$; the covered fraction stays at least $0.03$, as $F_{23,29}(0.0225)>0.03$ and
$F_{23,55}(0.024)>0.03$, and the ceilings leave $796$ witnesses after $30$ rounds and $4$ after $56$. For $q\ge25$
retain $\lceil0.75m\rceil$ before each of $4q-11$ rounds; the fraction stays at least $0.03$ because
$F_{q,t}(0.0225)\ge F_{25,100}(0.0225)>0.03$ for $t\le4q$ ($b_q$ decreases in $q$ and $(t+4)/D\le4/(q^2+1)$), and fewer than
$4+0.75^{4q-11}\cdot0.031q^6<5$ witnesses remain ($\lceil\theta m\rceil<\theta m+1$), as $0.75^{4q-11}\cdot0.031q^6<1$ at $q=25$ and the ratio
$0.75^4(26/25)^6<1$ bounds its growth. With at most four witnesses, three rounds give
$0.030\to0.036\to0.040\to0.042$; halving (fraction $\ge0.021$) and four rounds give
$0.021\to0.025\to0.031\to0.037\to0.042$; halving again and four more rounds leave one witness reaching $0.042n$ ends,
a contradiction. Each arrow follows from~\eqref{eq:step} with the smaller of $F_{23,66}$ and $F_{25,100}$ at its input,
and all time indices are at most $66$, respectively $4q-1$.

\emph{Closing.} Take seven disjoint intervals of the above length; they fit as $7(0.142n+8)<0.997n$. Move the first end
in at most three rotations to a vertex good for all seven ($7\cdot0.03<0.44$); at most three intervals break; keep four
intact ones. From this path as reference move the other end, barring pivots in the four intervals on the third
rotation (fraction at most $4(0.142+8/n)<0.569$), to a vertex good for all four ($s_3>0.12$, while the four intervals have fewer than $4\cdot0.03n$ bad vertices in all); only the first
two rotations can break these intervals, so two remain intact. Rotating independently inside these two, as in
Proposition~\ref{prop:large}, gives disjoint reachable sets of fraction at least $0.042>1/(q+1)$, and
Lemma~\ref{lem:mix} closes a cycle through $J$ on the vertex set of $P$. It is Hamiltonian by the connectivity argument
of Proposition~\ref{prop:large} ($1-b_q(s)-s>5/n$ for $1/n\le s\le\frac12$).
\end{proof}

\section{Dimension seven, \texorpdfstring{$q\le19$}{q <= 19}}\label{sec:finite}

\subsection{The binary case}

For $q=2$, $n=93$, $N=127$ and $M_2(3)$ has $2\cdot11\,811$ vertices. With $\alpha^7=\alpha+1$ and exponents of $\alpha$ as
coordinates on $C\cong\mathbf Z/127$, an explicit block of $186$ subspaces (93 three-spaces and 93 four-spaces,
alternating, each nested in the next) and the shift $\alpha^{114}$ give a Hamilton cycle: the block followed by its
images under multiplication by $\alpha^{114r}$, $r=1,\dots,126$. This is Etzion's criterion~\cite[Theorem~1]{Etz14} with
$\ell=114$, $\gcd(114,127)=1$. The block was found by doubling a greedy path in $G$ (a labelled closed walk in the sense
of Section~\ref{sec:lift}). The full cycle of $23\,622$ subspaces is in the repository with two independent checkers,
and the statement is proved in Lean (Section~\ref{sec:verify}).

\subsection{Certificates for \texorpdfstring{$3\le q\le19$}{3 <= q <= 19}}

For each of the eleven prime powers $3\le q\le19$, a deterministic search produced a Hamilton cycle of $G$ through the
path $J$ of Corollary~\ref{cor:odd}, with $x$ a primitive root of an explicit polynomial $x^7=c_0+c_1x+c_2x^2$; this
suffices by Corollary~\ref{cor:odd}. A certificate lists the cycle. Each index is written as a pair $(A,B)$ of
exponents: with $a=x^A$ and $b=x^B$ (the exponent $-1$ encoding $0$), the $3$-space is the kernel of the linearised
polynomial $z^{q^3}+az^{q^2}+bz^q-z$ (on subspace polynomials see~\cite{BEGR}). A monic
$q$-polynomial of $q$-degree $3$ with a $3$-dimensional kernel is the subspace polynomial of that kernel, and its
linear coefficient changes by $c^{q^3-1}$ under $U\mapsto cU$; as $\gcd(q^3-1,q^7-1)=q-1$, the normalisation $-1$
makes distinct pairs correspond to distinct orbits. The stream lists $n$ distinct representatives (for $q=17,19$, $n/7$) followed by one closing row, which equals
the first row (for $q=17,19$, the first row twisted by a power of the Frobenius). For $q=17,19$ the certificate lists $n/7$ indices and
closes up under the Frobenius $z\mapsto z^q$, which preserves adjacency; the checker verifies that each listed index has
Frobenius orbit of size $7$ with distinct orbit minima and that the closing row is the first row twisted by $j$ with
$\gcd(j,7)=1$, so the listed rows and their Frobenius images cover all $n$ orbits.

The checker \texttt{audit.cpp} shares no code with the search. It builds $K$ and $L$ from the stated polynomials and
verifies that every nonzero element of $K$ is invertible and that $x$ has multiplicative order exactly $q^7-1$ (so $L$
is a field and $x$ is primitive); that $x^h\in K^*(1+x)$ and $\gcd(2h-1,N)=1$ for the stated $h$, which is the generator
condition of Corollary~\ref{cor:odd}; that every row has a kernel of dimension $3$; that consecutive rows are adjacent
(the nine products of basis vectors span a proper subspace); that the first five rows lie in the orbits of
$W_1,S,W_{1+x},T,W_x$ (rank tests against $S+uT$ and against the annihilators of $S$ and $T$); and that the rows are
distinct and number $n$. Table~\ref{tab:finite} lists the parameters; all eleven pass.

\begin{table}[ht]
\centering\small
\begin{tabular}{rrrrrr}
$q$ & poly.\ code & $h$ & $n$ & rows & twist\\\hline
3&11&1004&847&847&0\\
4&27&2278&4433&4433&0\\
5&7&1915&16401&16401&0\\
7&10&16807&120443&120443&0\\
8&83&279314&266817&266817&0\\
9&13&486002&538813&538813&0\\
11&18&1595587&1787655&1787655&0\\
13&132&2014449&4857737&4857737&0\\
16&34&7&16847105&16847105&0\\
17&20&6606402&24226293&3460899&1\\
19&162&18737540&47183423&6740489&6
\end{tabular}
\caption{The finite cases. The polynomial code lists $c_0,c_1,c_2$ as base-$q$ digits; $\F_4,\F_8,\F_{16}$ are
$\F_2[y]$ modulo $y^2+y+1$, $y^3+y+1$, $y^4+y+1$, and $\F_9=\F_3[y]/(y^2+1)$, with field elements coded by their
coefficient digits.}\label{tab:finite}
\end{table}

\section{Proofs of the theorems}

\begin{proof}[Proof of Theorem~\ref{thm:k3}]
For $q=2$ see Section~\ref{sec:finite}. For $3\le q\le19$, Table~\ref{tab:finite} and Corollary~\ref{cor:odd}. For
$q\ge23$, $n$ is odd, and Proposition~\ref{prop:k3} with Corollary~\ref{cor:odd} (with $x$ from Lemma~\ref{lem:x} and
the five distinct indices of Lemma~\ref{lem:distinct}) gives the cycle.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:large}]
If $n$ is odd, take $x$ from Lemma~\ref{lem:x}, $J=(W_1,S,W_{1+x},T,W_x)$ (Lemma~\ref{lem:distinct}) and $H=G$ in
Proposition~\ref{prop:large}, then Corollary~\ref{cor:odd}. If $n$ is even, take $H=G-S$ and $J=(V_c,V_b)$ in
Proposition~\ref{prop:large}, then Lemma~\ref{lem:evenpath}.
\end{proof}

\section{Remarks}\label{sec:verify}

The bound $q\ge16k^2$ in Theorem~\ref{thm:large} is chosen for simple estimates and is not the limit of the method:
the estimates of Proposition~\ref{prop:large} also hold for some smaller $q$ (for instance $k=4$, $q=251$), and we have
not determined their exact range. The general theorems in the introduction leave only finitely many pairs open, but
without explicit thresholds; small cases such as $k=4$, $q=2$ are covered by no argument we know. Three things limit the method for small $q$: the mixing lemma needs reachable sets of
fraction above $1/(q+1)$; the rotations must leave two intervals intact; and the orbit count $n\approx q^{k(k-1)}$
grows faster than the number of rotations the estimates allow.

\paragraph{Verification.} The case $q=2$ of Theorem~\ref{thm:k3} is proved in Lean~4 with Mathlib~\cite{mathlib}
(theorem \texttt{M\_isHamiltonian}), stated with Mathlib's \texttt{SimpleGraph.IsHamiltonian} for the
graph on the $3$- and $4$-dimensional submodules of $(\mathbf Z/2)^7$, using only the standard axioms. The Lean proof
follows the construction: finite checks on the $186$ listed subspaces, the action of multiplication by $\alpha$, an
orbit argument for distinctness (a shift fixing a set of $7$ or $15$ exponents fixes their sum, so it is zero modulo
$127$), and the count $\gb73=11\,811$ obtained from Mathlib's count of linearly independent families. Eleven planted
false variants of the statements are all rejected. The arguments for $q\ge3$ are not in Lean. The certificates for
$3\le q\le19$ are regenerated by the search and checked by \texttt{audit.cpp}. The numerical inequalities of
Proposition~\ref{prop:k3} at $q=23$ and $q=25$ are evaluated in exact rational arithmetic by two separate scripts; the
range $q>25$ follows from the monotonicity stated in the proof. The inequalities of Proposition~\ref{prop:large} are
proved in the text; one script also evaluates them at sample values of $k$ and $q$. Everything is at
\url{https://github.com/jvvk/mathematics/tree/main/q-middle-levels}.

\paragraph{Acknowledgements.} The problem and the conjectures are Etzion's~\cite{Etz14,EtzSurvey}. The mathematics
of this note (the orbit graph and its labels, the switch of Lemma~\ref{lem:odd} and the even-case insertion, the choice
of $x$, the expansion estimate, the rotation arguments of Propositions~\ref{prop:large} and~\ref{prop:k3}, the binary
block and the searches and checker for $3\le q\le19$) was found by OpenAI's Codex (gpt-6.3-astra) in a session set up by
the author. Anthropic's Claude (Opus~5.5) ran the literature search, checked the proofs, wrote the Lean formalisation and
the independent checks for $q=2$ and for the numerical bounds, reran the finite audits, and drafted this text. A
Codex referee review of the release found the general theorems cited in the introduction and several corrections. The
author takes responsibility for the content.

\bigskip
\noindent Vamshi Jandhyala, London, UK.

\end{document}